\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\cd}{c_{\mathrm{dec}}}
\title{Haj\'os' Cycle Decomposition Conjecture for Graphs of Girth at Least Seven}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Every finite simple even graph of girth at least seven admits a partition of its edges into fewer than $(71159/142800)n$ simple cycles, where $n$ is its number of vertices. This implies the Haj\'os bound $\lfloor(n-1)/2\rfloor$. For girth at least eight the bound improves to fewer than $2n/5$ cycles. More generally, for girth at least $g$ the number is at most $(1+O(\log g/g))n/g$ as $g\to\infty$, with asymptotically optimal leading constant. All the bounds are constructive in polynomial time.
\end{abstract}

A graph is even if every vertex has even degree. We allow disconnected graphs and isolated vertices, and take the girth of a forest to be infinity. Write $\cd(G)$ for the minimum size of an edge partition into simple cycles. The general Haj\'os conjecture asks for $\cd(G)\le\lfloor(n-1)/2\rfloor$ \cite[Conjecture 1.2]{klmn}; neither cycle covers nor the conjecture on subdivisions and chromatic number are intended here.

\begin{theorem}\label{main}
Let $G$ be a finite simple even graph on $n\ge1$ vertices.
\begin{enumerate}
\item If its girth is at least seven, then $\cd(G)<(71159/142800)n<0.499n$.
\item If its girth is at least eight, then $\cd(G)<(239833/601020)n<2n/5$.
\item If its girth is at least $g\ge5$, put $r=\lfloor(g-1)/2\rfloor$. For any positive integer $k$,
\[
\cd(G)\le \frac{n}{g}\left(1+\frac1k\right)
[g(2k+1)]^{1/r}\frac{r}{r-1}.
\]
In particular the bound is $(1+O(\log g/g))n/g$, uniformly in $n$, and its leading coefficient is asymptotically best possible.
\end{enumerate}
The asserted partitions can be found in polynomial time for fixed parameters, and choosing $k=g$ in the asymptotic assertion is also polynomial time.
\end{theorem}
\begin{corollary}
The Haj\'os bound holds if the maximum number of edge-disjoint cycles of lengths three through six is at most $n/1000$, or if the corresponding maximum for lengths three through seven is at most $n/10$.
\end{corollary}
For either assertion, remove an inclusion-maximal packing of the indicated short cycles. The residual graph is even and has the required girth, and its partition together with the packing has strictly fewer than $n/2$ cycles.

\section{Two constructive long-cycle bounds}
For real $z\ge2$, define the Moore expressions
\[
 M_{2r+1}(z)=1+z\sum_{i=0}^{r-1}(z-1)^i,\qquad
 M_{2r+2}(z)=2\sum_{i=0}^{r}(z-1)^i.
\]
By Alon, Hoory and Linial \cite[Theorem 1]{ahl}, a graph with girth at least $g$ and average degree at least $z$ has at least $M_g(z)$ vertices; the expressions increase with $g$ and with $z$ in this range.

Let $H$ have average degree $d$ and girth at least $g\ge5$. Choose a nonempty induced subgraph $J$ of maximum edge density $\mu=e(J)/|V(J)|\ge d/2$. We may take a connected component of $J$ of density $\mu$. For every nonempty $S\subseteq V(J)$, at least $\mu|S|$ edges of $J$ meet $S$, by subtracting $e(J-S)\le\mu(|V(J)|-|S|)$; the same bound is immediate when $S=V(J)$. In particular $\delta(J)\ge\mu$.
\begin{lemma}\label{dfs}
If $a=1+1/k$ and $d\ge2a$, a depth-first search of $J$ gives a cycle of length at least $M_g(d/a)/(2k+1)$.
\end{lemma}
\begin{proof}
Let $b$ be the largest length of a fundamental cycle from a non-tree edge in the depth-first search. Such an edge exists since $J$ has average degree at least two. Every edge joins comparable vertices in the rooted tree and has tree-length at most $b-1$. If $|V(J)|\le kb$, apply the Moore bound to $J$ itself. Otherwise choose a deepest vertex $v$ whose rooted subtree has at least $kb$ vertices. Each child subtree has fewer than $kb$. If their union has at least $kb$, add whole child subtrees until first reaching $kb$; otherwise take the entire subtree rooted at $v$, which has exactly $kb$ vertices. The resulting set $S$ satisfies $kb\le|S|\le2kb$. The external neighbors all lie on the ancestor chain from $v$ (possibly including $v$), where at most $b$ vertices can be reached by an edge from $S$. Thus $Y=S\cup N_J(S)$ satisfies $|Y|\le(2k+1)b$ and $|Y|\le a|S|$. The induced graph on $Y$ contains every edge of $J$ meeting $S$, so its average degree is at least $d/a$. The Moore bound proves the claim.
\end{proof}
For the second bound, extend a simple path in $J$ at one end $v$ until there is no unused neighbor. All $\deg_J(v)$ neighbors lie on the path including its preceding vertex. Any two consecutive neighbors along the path are separated by at least $g-2$ edges, or they form with $v$ a shorter cycle. If $\deg_J(v)\ge2$, closing to the furthest neighbor gives length at least $2+(\deg_J(v)-1)(g-2)$. Thus when $d>4$ the bound is $2+2(g-2)$, and when $d>6$ it is $2+3(g-2)$.

\section{Charging the cycles to density}
Keep all $n$ vertices. Repeatedly delete a cycle of length at least $L(t)$ from the current residual graph of average degree $t$, for any common positive nondecreasing bound $L$. The residual graph remains even and still has girth at least $g$, and has a cycle whenever it has an edge. A deletion of length $\ell$ costs
\[
 \frac n2\int_{t-2\ell/n}^t\frac{du}{L(u)}
 \ \ge\ \ell/L(t)\ \ge\ 1.
\]
Consequently the number of cycles is at most $(n/2)\int_0^{d(G)}du/L(u)$, strictly less than the same integral to infinity when finite.

Take $k=3$, $y=3t/4-1$. For girth seven choose $L=7$ up to degree $4$, $L=12$ on $(4,6]$, $L=17$ on $(6,7]$, and $L=\max(17,y^2(y+2)/7)$ above $7$. The path bound and Lemma~\ref{dfs} with $M_7=y^3+2y^2+2y+2$ justify these choices. Dropping the maximum in the tail increases the integral, and the result after division by $n$ is strictly less than
\[
\frac27+\frac1{12}+\frac1{34}
+\frac{14}3\left(\frac2{17}-\frac14\log\frac{25}{17}\right).
\]
Indeed $1/[y^2(y+2)]=1/(2y^2)-1/(4y)+1/[4(y+2)]$ and the initial tail value is $y=17/4$. The alternating series for the logarithm through term six gives the strict lower bound
\[
\log(25/17)>\sum_{i=1}^{6}(-1)^{i-1}(8/17)^i/i
=\frac{139446808}{362063535}>\frac{77}{200}.
\]
Substitution yields $71159/142800<499/1000$, and an integer less than $n/2$ is at most $\lfloor(n-1)/2\rfloor$.

For girth eight use $8$ through degree $4$, $14$ on $(4,6]$, and $\max(14,2(1+y)(1+y^2)/7)$ thereafter. Here $M_8=2(1+y)(1+y^2)$. After dropping the maximum in the tail and substituting $z=1/y$, the resulting upper bound on $\cd(G)/n$ is
\[
\frac14+\frac1{14}+\frac73\int_0^{2/7}
 \frac{z(1-z)}{1-z^4}\,dz
\le\frac14+\frac1{14}+\frac73\frac{2401}{2385}
 \left(\frac{(2/7)^2}{2}-\frac{(2/7)^3}{3}\right)
=\frac{239833}{601020}.
\]
The lower-cutoff integral bound for finite $d(G)$ is strict. Empty graphs satisfy the claimed inequalities too.

For general $g$, use $L(t)=g$ until $t\ge2a$ and then $L(t)=\max(g,(t/a-1)^r/(2k+1))$. Write $Y=[g(2k+1)]^{1/r}$. The switch is at $a(1+Y)$, and integration gives the sharper coefficient $a(1+Y+Y/(r-1))/(2g)$ for $\cd(G)/n$. Since $1\le Y$, this is at most $aYr/[g(r-1)]$. For $k=g$, $Y=1+O(\log g/g)$. Conversely $q$ cycles of length $g$ glued at one common vertex have $1+q(g-1)$ vertices and require exactly $q$ cycles, since a simple cycle cannot pass from one component of the graph minus the common vertex to another. This gives asymptotically the same leading constant even among connected graphs.

\section{Algorithm and a comparison argument}
For a residual graph with $m>0$ edges there are at most $(m+1)n$ candidate densities $i/j$, $0\le i\le m$, $1\le j\le n$. For a rational threshold $s\ge0$ construct a network with an arc of capacity $1$ from the source to each edge node, arcs of capacity $m+1$ from each edge node to its two endpoint nodes, and an arc of capacity $s$ from each vertex node to the sink. A minimum cut has value
$m-\max_{S\subseteq V(H)}(e(H[S])-s|S|)$.
No minimum cut crosses a capacity-$m+1$ arc, and for a given set of source-side vertices it is optimal to include every edge node with both endpoints in the set. Thus threshold comparisons, for example binary search over the sorted candidate densities with midpoints as thresholds, determine $\mu$. A cut at $s=\mu-1/(2n^2)\ge0$ exhibits a maximizing set, because distinct candidate densities differ by at least $1/n^2$. Network sizes and capacity bit lengths are polynomial. Compute the available depth-first, path, and ordinary cycle witnesses and choose a longest among these candidates, not a globally longest cycle. At most $m$ deletions are required.

For comparison, for girth at least nine one can avoid the depth-first density lemma (not the charging step). Conlon, Fox and Sudakov \cite[Lemma 2.2]{cfs} partition an $n\ge3$ vertex graph of circumference $b$ into pieces of order at most $b+2$ with sum of orders at most $3n-6$. If $d\ge6$, a piece has average degree at least $d/3$. Putting $y=d/3-1$, the Moore bound gives $b\ge y^4+2y^3+2y^2+2y\ge7y^{16/7}$ by the arithmetic--geometric mean inequality. Charging with $9$ up to degree $6$ and then $\max(9,7y^{16/7})$ yields strictly fewer than $n(1/3+1/6)=n/2$ cycles. This alternate argument does not give the girth-seven assertion or an algorithm for finding a longest cycle.

\noindent AI tools used: ChatGPT
\end{document}